\documentclass[10pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=0.85in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\title{Super-Geometric Affine Avoidance Below Double-Logarithmic Gaps and a Routing-Tree Barrier for Erd\H{o}s Problem~\#120}

\author{Reid Ryo Kawane\\
\small R4 Industries Kaua\textquoteleft i LLC\\
\small ORCID: \href{https://orcid.org/0009-0001-5616-7112}{\texttt{0009-0001-5616-7112}}}

\date{January 4, 2027}

\begin{document}
\maketitle

\begin{abstract}
The Erd\H{o}s similarity conjecture asks whether, for every infinite set $A\subset\mathbb R$, there is a set of positive Lebesgue measure containing no nontrivial affine copy of $A$. OpenAI~\cite{OAI-geo} proved this for geometric sequences using finite routing trees, and Jiang and Xi~\cite{JX2026} extended it to positive null sequences $(a_n)$ with $\liminf_{n\to\infty}a_{n+1}/a_n>0$. We prove that every strictly decreasing positive null sequence $(a_n)$ with $\limsup_{n\to\infty}a_{n+1}/a_n<1$ and $g_n:=\ln(a_n/a_{n+1})=o(\ln\ln n)$ is avoided by compact subsets of $[0,1]$ of measure arbitrarily close to one. We also give a criterion based on arbitrarily sparse finite blocks and treat countable families simultaneously. Conversely, suppose the gaps have a nondecreasing minorant $\gamma$ with $\liminf_{n\to\infty}\gamma(n)/\ln\ln n=c>0$. Under the span and union-bound hypotheses stated below, balanced-depth routing trees cannot then certify avoidance when the density budget satisfies $p<c/(2+c)$.
 The December~11, 2026 AI review on Erd\H{o}s Problem a Day~\cite{EPAD120} examined Zenodo versions~2 and~3 of the preprint, not the present manuscript: it verified Theorem~1 and Corollary~2.2 of those versions and left Theorem~3(B) unchecked.
\end{abstract}

\textbf{Keywords:} Erd\H{o}s Similarity Conjecture, Erd\H{o}s Problem~\#120, affine avoidance, super-geometric sequences, preorder routing trees.

\section{Introduction}\label{sec:intro}

A set $A \subset \mathbb{R}$ is called \emph{measure universal} if every measurable set $E \subset \mathbb{R}$ of positive Lebesgue measure contains a nontrivial affine copy $x + sA$ with $x \in \mathbb{R}$ and $s \neq 0$. Erd\H{o}s~\cite{Erd1974} (Problem~\#120~\cite{Bloom120}) conjectured that no infinite set $A \subset \mathbb{R}$ is measure universal. Falconer~\cite{Fal1984} and Eigen~\cite{Eig1985} proved the conjecture for positive decreasing null sequences with $a_{n+1}/a_n\to1$; see also Bourgain~\cite{Bou1987} and Kolountzakis~\cite{Kol1997}.

OpenAI introduced finite preorder routing trees, first for the dyadic sequence~\cite{OAI-dyad,OAI-lean} and then for every geometric sequence $(\alpha^n)$ with fixed $\alpha\in(0,1)$~\cite{OAI-geo}; see~\cite{IY2026} for an exposition. Jiang and Xi~\cite{JX2026} extended the framework to all positive null sequences with $\liminf_{n\to\infty}a_{n+1}/a_n>0$. Their Section~6, and~\cite[Section~1]{KM2026}, noted that strictly super-geometric sequences, those with $a_{n+1}/a_n\to0$, remained outside these methods.

This paper gives the definitions and proof sketches for the results recorded in version~3 of~\cite{Kaw2026-120}. References such as v3, Lemma~2 identify the corresponding statements there. The construction works when $g_n=o(\ln\ln n)$ and, more generally, when suitable finite blocks occur arbitrarily far out, however sparsely. In the other direction, its union-bound criterion fails for balanced-depth trees when the gaps have a nondecreasing minorant growing at least linearly in $\ln\ln n$. These statements do not cover every oscillating gap sequence.

Throughout, $|E|$ denotes the Lebesgue measure of $E$, $\rho$ denotes the density of a periodic measurable subset of $\mathbb R$, and $\{z\}$ denotes the fractional part of $z$.

\section{Routing Trees and the Union-Bound Criterion}\label{sec:defs}

\begin{definition}[Finite blocks and nested grids]\label{def:grids}
Fix $\beta,p,q\in(0,1)$ and a finite block $b_1>b_2>\cdots>b_L>0$ such that $2b_1\le1/4$ and $b_{j+1}\le\beta b_j$ for $1\le j<L$. We call $p$ the \emph{density budget} and $q$ the \emph{selector bias}. Set $c_\beta=4/(1-\beta)$ and
\[
 N_j=2^{\lceil\log_2(c_\beta/b_j)\rceil},\qquad
 \Lambda_j=N_j^{-1}\mathbb Z,\qquad
 J_j(z)=\lfloor N_j\{z\}\rfloor .
\]
Thus $c_\beta/b_j\le N_j<2c_\beta/b_j$, and the dyadic grids $\Lambda_j$ are nested. For an integer $r_0\ge2$ and $L\ge r_0$, define the \emph{sliding-average logarithmic gap}
\[
 \Gamma=\max_{\substack{1\le u<v\le L\\ v-u\ge r_0-1}}
 \frac{\ln(b_u/b_v)}{v-u}.
\]
\end{definition}

\begin{definition}[Leaf-default preorder routing tree]\label{def:tree}
Let $m\ge1$, $d\ge1$, and $g\ge1$ be integers; $g$ is the \emph{spacer count}. The tree has a root of height $d$. Every internal node $P$ of height $h\in\{1,\dots,d\}$ has $m$ non-default children $P_1,\dots,P_m$ and one \emph{default leaf}, denoted $\ell_{P,\mathrm{def}}$. Each $P_i$ is internal of height $h-1$ if $h\ge2$, and is a leaf if $h=1$. There are $K=\sum_{\ell=1}^d m^\ell$ non-default edges.

List the non-default edges in preorder. Assign to an edge $e$ leaving a node of height $h$ an index window $W_e=[a_e,b_e]\cap\mathbb N$ of length $r_h$, with $g$ unused indices between consecutive windows, where
\begin{align*}
 \sigma_0&=0,\qquad r_1=r_0,\qquad \sigma_1=mr_0+(m-1)g,\\
 r_h&=\max\{r_0,g+\sigma_{h-1}\},\qquad
 \sigma_h=m(r_h+g+\sigma_{h-1})+(m-1)g\quad(2\le h\le d).
\end{align*}
The quantity $\sigma_d$ is the total index span, and we assume $L\ge\sigma_d$. Write $b_e^*$ for the largest window endpoint among $e$ and the edges in the subtree below $e$.

Assign each non-default edge $e$ a table $S_e$ on $\{0,\dots,N_{b_e}-1\}$ of independent Bernoulli$(q)$ variables. Assign each leaf $\ell$ a terminal table $T_\ell$ of Bernoulli$(p)$ variables, at resolution index $\kappa(\ell)=b_e$ if $\ell$ is a non-default leaf with incoming edge $e$, and at $\kappa(\ell_{P,\mathrm{def}})=b_{(P,m)}$ for a default leaf. All tables are mutually independent. Route $z\in\mathbb R$ from the root by taking, at each internal node $P$, the first child $i\le m$ for which $S_{(P,i)}(J_{b_{(P,i)}}(z))=1$, or the default leaf if there is no such child. If $\ell(z)$ is the leaf reached, set
\[
 B=\left\{z\in\mathbb R:T_{\ell(z)}\bigl(J_{\kappa(\ell(z))}(z)\bigr)=1\right\}.
\]
\end{definition}

In Theorem~\ref{thm:3}(B), each internal node $P$ may instead choose its own integer $m_P\ge2$, selector bias $q_P\in(0,1)$, and integer window length $r_P\ge2$, the same for all non-default edges leaving $P$. The windows are again assigned consecutively in preorder. We call such a tree \emph{balanced-depth} when all non-default leaves have the same depth $d$. The \emph{default probability} is the probability that the route of a fixed point ends at a default leaf.

\begin{lemma}[Span; v3, Lemma~1]\label{lem:span}
For every non-default edge $e$ leaving a node of height $h$, $b_e^*-a_e+1\le2r_h$. For all integers $m,d,r_0,g\ge1$,
\[
 \sigma_d<(3m)^d(r_0+g).
\]
\end{lemma}
\begin{proof}
For $h\ge2$, the recursive definition gives $r_h+g+\sigma_{h-1}\le2r_h$; the window of $e$, its following spacer, and the subtree below it occupy at most this many indices. The case $h=1$ is immediate. Set $F_h=\sigma_h+r_0+g$. Then $F_1=(m+1)r_0+mg\le3m(r_0+g)$. For $h\ge2$, $r_h\le F_{h-1}$, so $F_h\le2mF_{h-1}+r_0+mg\le3mF_{h-1}$. Since $\sigma_d<F_d$, induction completes the proof.
\end{proof}

\begin{lemma}[Stability and separation; v3, Lemma~2]\label{lem:stable}
For each noninitial edge $e$, let $b'(e)$ be the right endpoint of the preceding window, and define
\[
 \mathcal S=\left\{x\in\mathbb R:(x,x+2b_{a_e}]\cap\Lambda_{b'(e)}=\emptyset
 \text{ for every noninitial edge }e\right\}.
\]
Then $\rho(\mathbb R\setminus\mathcal S)<4Kc_\beta\beta^{g+1}$. If $x\in\mathcal S$, $n\in W_e$, and $t\in[1,2]$, every edge $f$ preceding $e$ satisfies $J_{b_f}(x+tb_n)=J_{b_f}(x)$. Moreover, for every $x\in\mathbb R$, $t\in[1,2]$, and edge $e$, the points $\{x\}\cup\{x+tb_n:n\in W_e\}$ have pairwise distinct keys at every resolution $j\ge b_e$.
\end{lemma}
\begin{proof}[Proof sketch]
The indices $b'(e)$ and $a_e$ are separated by $g$ unused indices, so
\[
 2N_{b'(e)}b_{a_e}<4c_\beta\frac{b_{a_e}}{b_{b'(e)}}\le4c_\beta\beta^{g+1}.
\]
Summing over the noninitial edges gives the density bound, and nesting gives stability at every coarser resolution. The total displacement is at most $1/4$ because $2b_1\le1/4$. Within a window $W_e$, successive points differ by at least $(1-\beta)tb_{b_e}$, which is larger than $1/N_{b_e}$; this gives distinct keys.
\end{proof}

\begin{lemma}[Routing and failure probability; v3, Lemma~3]\label{lem:route}
The random periodic set $B$ satisfies $\mathbb E[\rho(B)]=p$. For fixed $x$, the probability that the route of $x$ never takes a default leaf is $\bigl(1-(1-q)^m\bigr)^d$.

Fix $x\in\mathcal S$, and let $\mathcal F_x$ be generated by $S_e(J_{b_e}(x))$ over all non-default edges $e$. Let $\xi$ be an atom of $\mathcal F_x$ on which the route of $x$ first reaches a default leaf, at a node $U$ of height $h$, and put $r=r_h$. For $1\le i\le m$, let $\ell_i(z)$ be the terminal leaf reached starting at child $U_i$, and define
\[
 Q_i(z)=S_{(U,i)}\bigl(J_{b_{(U,i)}}(z)\bigr)\,
 T_{\ell_i(z)}\bigl(J_{\kappa(\ell_i(z))}(z)\bigr).
\]
Then, for $n\in W_{(U,i)}$ and $t\in[1,2]$, $Q_i(x+tb_n)=1$ implies $x+tb_n\in B$. For every fixed $t\in[1,2]$,
\[
 \mathbb P\bigl(Q_i(x+tb_n)=0\text{ for all }1\le i\le m\text{ and }n\in W_{(U,i)}\bigm|\xi\bigr)
 =(1-qp)^{mr}.
\]
\end{lemma}
\begin{proof}[Proof sketch]
Each route selects its terminal table entry without having examined that entry, so every point belongs to $B$ with probability $p$. At each internal node the route takes the default leaf with probability $(1-q)^m$, and distinct nodes use independent selectors.

By Lemma~\ref{lem:stable}, each point $x+tb_n$ with $n\in W_{(U,i)}$ follows the route of $x$ down to $U$, and uses a selector address different from that of $x$. Terminal resolutions below $U_i$ lie between $b_{(U,i)}$ and $b^*_{(U,i)}$. By separation and nesting, the terminal addresses are distinct across the tests. Averaging over the selectors therefore gives conditional failure probability $\bigl((1-q)+q(1-p)\bigr)^{mr}=(1-qp)^{mr}$.
\end{proof}

\begin{lemma}[Union-bound criterion; v3, Lemma~4]\label{lem:union}
In the setting of Lemma~\ref{lem:route},
\[
 \mathbb P\bigl(\exists t\in[1,2]\ \forall n\in\{1,\dots,L\}:\ x+tb_n\notin B\bigm|\xi\bigr)
 \le \bigl(4+2mr(1+2c_\beta e^{2\Gamma r})\bigr)e^{-qpmr}.
\]
Consequently, if
\[
 qpm\ge2\Gamma+2,\qquad
 r_0=\max\left\{2,\left\lceil\ln\frac{8c_\beta m}{p}\right\rceil+1\right\},
\]
this conditional probability is strictly less than $p$. In particular, $r_0$ does not depend on $\Gamma$.
\end{lemma}
\begin{proof}[Proof sketch]
As $t$ varies over $[1,2]$, the relevant keys change only when points cross the grids. For a child edge $e$ of $U$, Lemma~\ref{lem:span} and the definition of $\Gamma$ give
\[
 b_nN_{b_e^*}<2c_\beta\frac{b_{a_e}}{b_{b_e^*}}
 \le2c_\beta e^{\Gamma(b_e^*-a_e)}\le2c_\beta e^{2\Gamma r},
 \qquad n\in W_e.
\]
Counting the crossings and taking one representative in each interval between them gives at most $4+2mr(1+2c_\beta e^{2\Gamma r})$ values of $t$. The first inequality follows from Lemma~\ref{lem:route} and a union bound. Under the stated conditions, $r\le e^r$ bounds the right-hand side by
\[
 (4+2m+4c_\beta m)e^{-r}<8c_\beta m e^{-r_0}<p.
\]
\end{proof}

\begin{proposition}[Finite-block periodic hitting set; v3, Proposition~2.1]\label{prop:block}
Let $A\subset(0,\infty)$ with $0\in\overline A$, and fix $p,\beta,q\in(0,1)$ and an integer $m\ge1$. Set
\begin{align*}
 d&=\left\lceil(1-q)^{-m}\ln(2/p)\right\rceil,\qquad
 K=\sum_{\ell=1}^d m^\ell,\\
 g&=\left\lceil\frac{\ln(4Kc_\beta/p)}{\ln(1/\beta)}\right\rceil,\qquad
 r_0=\max\left\{2,\left\lceil\ln\frac{8c_\beta m}{p}\right\rceil+1\right\},\\
 L_{\mathrm{req}}(m,p,q,\beta)&=\left\lceil(3m)^d(r_0+g)\right\rceil.
\end{align*}
Suppose $A$ contains a finite block $b_1>\cdots>b_L>0$ with $L\ge L_{\mathrm{req}}$, $2b_1\le1/4$, $b_{i+1}\le\beta b_i$, and $\Gamma\le(qpm-2)/2$. Then there is an open $1$-periodic set $H\subset\mathbb R$ with $\rho(H)\le6p$ such that $(x+tA)\cap H\ne\emptyset$ for every $x\in\mathbb R$ and $t\in[1,2]$.
\end{proposition}
\begin{proof}[Proof sketch]
The probability that a center never reaches a default leaf is at most $e^{-d(1-q)^m}\le p/2$. Hence Lemmas~\ref{lem:route} and~\ref{lem:union} give, for $x\in\mathcal S$,
\[
 \mathbb P\bigl(\exists t\in[1,2]\ \forall n\le L:\ x+tb_n\notin B\bigr)
 \le\bigl(1-(1-q)^m\bigr)^d+p<2p.
\]
The choice of $g$ gives $\rho(\mathbb R\setminus\mathcal S)<p$. Enlarge each realization $B$ to an open periodic set $B^+$ with $\rho(B^+)\le\rho(B)+p$. The closed set $R$ of resulting exceptional centers has expected density at most $3p$. Choose a realization with $\rho(B^+)+\rho(R)\le5p$, cover $R$ by an open periodic set $V$ with $\rho(V)\le\rho(R)+p$, and put $H=B^+\cup V$. If $x\in R$, points $a\in A$ arbitrarily close to zero satisfy $x+ta\in V$.
\end{proof}

\section{Positive Avoidance Results}\label{sec:positive}

\begin{theorem}[Super-geometric avoidance; v3, Theorem~1]\label{thm:1}
Let $(a_n)_{n\ge1}$ be a strictly decreasing positive null sequence with $\limsup_{n\to\infty}a_{n+1}/a_n<1$ and logarithmic gaps $g_n:=\ln(a_n/a_{n+1})$ satisfying
\[
 g_n=o(\ln\ln n)\qquad(n\to\infty).
\]
Then for every $\eta\in(0,1)$ there exists a compact set $E\subseteq[0,1]$ of Lebesgue measure $|E|>1-\eta$ containing no nontrivial affine copy $x+sA$ ($s\ne0$) of $A=\{a_n:n\ge1\}$.
\end{theorem}

In particular, Theorem~\ref{thm:1} applies to $a_n=\exp(-n(\ln\ln(n+15))^\theta)$ for every $\theta\in(0,1)$ and to $a_n=\exp(-n\ln\ln\ln(n+100))$. Writing these as $a_n=\exp(-n f(n))$, we have $g_n=f(n)+(n+1)(f(n+1)-f(n))$. Thus $g_n\sim(\ln\ln n)^\theta$ in the first family and $g_n\sim\ln\ln\ln n$ in the second. In both cases $g_n\to\infty$ and $g_n=o(\ln\ln n)$. Thus $a_n$ is strictly decreasing for all $n\ge1$, and $a_{n+1}/a_n\to0$; these families fall outside~\cite{JX2026}. The shifts $+15$ and $+100$ ensure that the iterated logarithms are defined and real for every $n\ge1$.

\begin{theorem}[Local finite-block sliding-average criterion; v3, Theorem~2]\label{thm:2}
Let $A\subseteq\mathbb R$ be bounded and infinite, and let $x_0\in\overline A$ be an accumulation point of $A$. Suppose there exists $\beta\in(0,1)$ such that for every $\varepsilon>0$ there exist an integer $r^*\ge1$ and finite blocks
\[
 x_0+\sigma\{b_1>\cdots>b_{L_j}\}\subseteq A,\qquad \sigma\in\{-1,1\},\qquad b_i>0,
\]
with lengths $L_j\to\infty$, satisfying $b_{i+1}\le\beta b_i$ and
\[
 \max_{\substack{1\le u<v\le L_j\\v-u\ge r^*}}\frac{\ln(b_u/b_v)}{v-u}
 \le\varepsilon\ln\ln L_j .
\]
Then for every $\eta\in(0,1)$ there is a compact set $E\subseteq[0,1]$ with $|E|>1-\eta$ containing no nontrivial affine copy of $A$.
\end{theorem}

The hypothesis of Theorem~\ref{thm:2} requires only the existence of such blocks of arbitrarily large length; the blocks may be arbitrarily far apart, and no bound is imposed on the distance between successive blocks. In the proof, the branching factor $m_j$ is recovered from the block length so that the trimmed block of length $L'_j$ satisfies the budget $L'_j\ge L_{\mathrm{req}}(m_j,p_k,q,\beta)$ and $\Gamma\le(qp_km_j-2)/2$ of Proposition~\ref{prop:block}.

\begin{proof}[Proof sketch for Theorem~\ref{thm:2}]
For each $\varepsilon>0$, infinitely many of the given blocks have the same sign. If a sign works for some $\varepsilon$, it also works for every larger value. Hence there is a fixed sign $\sigma_0$ that works, for arbitrarily large blocks, at every sufficiently small $\varepsilon>0$. Set $A'=(\sigma_0(A-x_0))\cap(0,\infty)$. Then $0\in\overline{A'}$, and avoiding every nontrivial affine copy of $A'$ avoids those of $A$.

Fix $q\in(0,1)$ and put $\Phi(q)=q/\ln(1/(1-q))$. For each $k\in\mathbb Z$, set $p_k=(\eta/64)4^{-|k|}$ and $\varepsilon=\Phi(q)p_k/4$. Since $A$ is bounded, deleting a number of leading elements bounded independently of $j$ ensures $2b_1\le1/4$; write $L'_j=L_j-O(1)$ for the remaining length. For large $L'_j$, choose
\[
 m_j=\left\lfloor\frac{\ln\ln L'_j-2\ln\ln\ln L'_j}{\ln(1/(1-q))}\right\rfloor.
\]
As in v3, Theorem~2,
\[
 \ln\ln L_{\mathrm{req}}(m_j,p_k,q,\beta)
 \le\ln\ln L'_j-\ln\ln\ln L'_j+O_{p_k,q,\beta}(1)<\ln\ln L'_j.
\]
Thus $L_{\mathrm{req}}\le L'_j$. Also $r_0(m_j,p_k)-1\to\infty$, so eventually $r_0-1\ge r^*$, while
\[
 qp_km_j\sim\Phi(q)p_k\ln\ln L'_j
 \qquad\text{and}\qquad
 2\Gamma+2\le\frac{\Phi(q)p_k}{2}\ln\ln L_j+2.
\]
Proposition~\ref{prop:block} therefore gives an open $1$-periodic set $H_k$ with $\rho(H_k)\le6p_k$. Every $s\ne0$ has the form $s=\pm2^kt$ with $k\in\mathbb Z$ and $t\in[1,2]$. The set
\[
 C=\bigcup_{k\in\mathbb Z}\bigl(2^kH_k\cup(-2^kH_k)\bigr)
\]
is open and meets every nontrivial affine copy of $A'$. Hence $E=[0,1]\setminus C$ is compact. For $k\ge0$, the measure of $\pm2^kH_k$ inside $[0,1]$ is at most $2^k\rho(H_k)$; for $k<0$, the smaller period gives the density $\rho(H_k)$. Therefore,
\[
 |C\cap[0,1]|\le\sum_{k\ge0}12\,2^kp_k+\sum_{k<0}12p_k
 =\frac{7\eta}{16}<\eta.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:1}]
Choose $\beta\in(0,1)$ and $N_0$ such that $a_{n+1}\le\beta a_n$ for all $n\ge N_0$. Given $\varepsilon>0$, choose $N_1\ge N_0$ large enough that $g_n\le(\varepsilon/2)\ln\ln n$ for all $n\ge N_1$. For all sufficiently large $L$, the block $\{a_{N_1}>\cdots>a_{N_1+L-1}\}$ satisfies $\ln\ln(N_1+L)\le2\ln\ln L$, and therefore every average logarithmic gap in this block is at most $\varepsilon\ln\ln L$. Taking $r^*=1$ and $x_0=0$, Theorem~\ref{thm:2} gives the result.
\end{proof}

\begin{corollary}[Countable simultaneous avoidance; v3, Corollary~2.2]\label{cor:22}
Let $(a_n^{(\ell)})_{n\ge1}$, $\ell\ge1$, be a countable family of sequences, each satisfying the hypotheses of Theorem~\ref{thm:1}. For every $\eta\in(0,1)$ there is a compact set $E\subseteq[0,1]$ with $|E|>1-\eta$ such that, for every $\ell\ge1$, $x\in\mathbb R$, and $s\ne0$, infinitely many distinct points of $\{x+sa_n^{(\ell)}:n\ge1\}$ lie outside $E$.
\end{corollary}
\begin{proof}
We adapt~\cite[Corollary~6.1]{JX2026}. Every tail $A_{\ell,N}=\{a_n^{(\ell)}:n\ge N\}$, with $N\ge1$, satisfies Theorem~\ref{thm:1}. Apply that theorem to obtain a compact set $E_{\ell,N}\subseteq[0,1]$ avoiding $A_{\ell,N}$ with $|[0,1]\setminus E_{\ell,N}|<\eta2^{-\ell-N}$, and put $E=\bigcap_{\ell,N\ge1}E_{\ell,N}$. Then $E$ is compact and
\[
 |[0,1]\setminus E|<\sum_{\ell,N\ge1}\eta2^{-\ell-N}=\eta.
\]
For fixed $\ell$, $x$, and $s\ne0$, every tail has at least one image point outside $E$, so infinitely many image points lie outside $E$.
\end{proof}

\begin{proposition}[Selector efficiency; v3, Proposition~4]\label{prop:selector}
The function
\[
 \Phi(q)=\frac{q}{\ln(1/(1-q))},\qquad 0<q<1,
\]
is strictly decreasing, and $\Phi(q)\to1$ as $q\to0^+$, but $\Phi(q)<1$ for every $q\in(0,1)$. In particular, $\Phi(1/2)=1/(2\ln2)\approx0.72135$ and $\Phi(0.05)\approx0.97479$.
\end{proposition}
\begin{proof}
For $0<q<1$,
\[
 \frac1{\Phi(q)}=\sum_{k=1}^{\infty}\frac{q^{k-1}}{k}
 =1+\frac q2+\frac{q^2}3+\cdots,
\]
which is strictly increasing and strictly greater than $1$, and tends to $1$ as $q\to0^+$.
\end{proof}

For gaps of size $(\ln\ln n)^\theta$, the heuristic balancing argument of v3, Proposition~4 gives the reduction factor $\bigl(\Phi(q)/\Phi(1/2)\bigr)^{1/(1-\theta)}$ for $\ln d$, relative to the value at $q=1/2$. For $\theta=3/4$, this factor is approximately $3.33$ at $q=0.05$, and it approaches $(2\ln2)^4\approx3.69$ only as $q\to0^+$. For the triple-log family, v3, Table~2 records reduction factors between $1.38$ and $1.43$, also at $q=0.05$.

\section{The Routing-Tree Barrier}\label{sec:barrier}

\begin{theorem}[Union-bound barrier for balanced-depth routing trees; v3, Theorem~3]\label{thm:3}
Let $(a_n)$ be a positive decreasing sequence with logarithmic gaps $g_n=\ln(a_n/a_{n+1})\ge\gamma(n)$, where $\gamma:[1,\infty)\to(0,\infty)$ is nondecreasing and $\liminf_{n\to\infty}\gamma(n)/\ln\ln n=c>0$. Fix a density budget $0<p<c/(2+c)$.
\begin{enumerate}[label=(\Alph*),leftmargin=2em]
\item \emph{Uniform routing trees.} There exists $\sigma_*>0$, depending only on $p$, $c$, and $\gamma$, with the following property. Consider any uniform preorder routing tree with $m\ge2$ non-default children per internal node, selector bias $q\in(0,1)$, height $d\ge1$, and window lengths $r_h\ge2$. If its total span satisfies $\sigma_d\ge\sigma_*$, it cannot satisfy both
\begin{enumerate}[label=(\roman*)]
\item the default condition $\bigl(1-(1-q)^m\bigr)^d<p$, and
\item the union-bound criterion
\[
 m\ln\frac1{1-qp}\,r_1>\sum_{j=a_e}^{b_e-1}g_j
\]
at some height-$1$ edge $e$ with $a_e\ge\sigma_d/2$.
\end{enumerate}
\item \emph{Nonuniform balanced-depth routing trees.} Fix $C\ge1$. Consider a sequence of balanced-depth preorder routing trees, indexed by their depths $d\to\infty$, in which every internal node $P$ has its own integer $m_P\ge2$, selector bias $q_P\in(0,1)$, and integer window length $r_P\ge2$. Assume that for every internal node $P$ and every non-default edge $e$ leaving $P$,
\begin{align}
 b_e^*-a_e&\le C r_P,\label{eq:spancontrol}\\
 m_P\ln\frac1{1-q_Pp}\,r_P&>\sum_{j=a_e}^{b_e^*-1}g_j.\label{eq:nodewise}
\end{align}
Then, for every fixed $x\in\mathbb R$ and every $\varepsilon>0$ with $c-\varepsilon>2p/(1-p)$,
\[
 \mathbb P\bigl(\text{the route of }x\text{ reaches a default leaf}\bigr)
 \le O_{C,\varepsilon}\!\left(d^{\,1-(c-\varepsilon)(1-p)/(2p)}\right)\longrightarrow0
 \qquad(d\to\infty).
\]
If $\gamma(n)\ge c\ln\ln n$ for all sufficiently large $n$, one may take $\varepsilon=0$. In particular, all sufficiently deep such trees violate the condition that the probability of never reaching a default leaf is less than $p$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
For $0\le x\le p<1$, $-\ln(1-x)\le x/(1-x)\le x/(1-p)$.

In (A), set $\lambda=qm$. The window of $e$ contains $r_1-1\ge r_1/2$ gaps, each at least $\gamma(a_e)$. Condition~(ii) therefore gives
\[
 \frac{p\lambda}{1-p}\ge m\ln\frac1{1-qp}
 >\frac12\gamma\bigl(\lfloor\sigma_d/2\rfloor\bigr),
 \qquad
 \lambda>\frac{1-p}{2p}\gamma\bigl(\lfloor\sigma_d/2\rfloor\bigr).
\]
For large $\sigma_d$, $\lambda>\ln2$, so $\delta:=(1-q)^m\le e^{-\lambda}<1/2$. Condition~(i) gives
\[
 d>\frac{1-\delta}{\delta}\ln\frac1p
 \ge\frac12 e^\lambda\ln\frac1p.
\]
For large $\sigma_d$, the preceding bound gives $d\ge2$. Since $m\ge2$ and all windows have length at least $2$, $\sigma_d\ge\sum_{\ell=1}^d 2^{\ell+1}>2^{d+1}$. Hence
\[
 \ln\ln\lfloor\sigma_d/2\rfloor\ge\lambda-O_p(1),
 \qquad
 \gamma\bigl(\lfloor\sigma_d/2\rfloor\bigr)
 \le\frac{2p}{1-p}\bigl(\ln\ln\lfloor\sigma_d/2\rfloor+O_p(1)\bigr).
\]
This contradicts the definition of $c$, because $p<c/(2+c)$ is equivalent to $c>2p/(1-p)$.

In (B), let $P_0$ be the root. The subtree below $(P_0,1)$ has depth $d-1$ and branching at least $2$, and therefore occupies at least $2^{d-1}$ indices. By~\eqref{eq:spancontrol}, $r_{P_0}\ge(2^{d-1}-1)/C$. Every internal node $P$ of depth $k\ge1$ occurs after the root's first window $[1,r_{P_0}]$, so its windows have at least $r_P/2$ gaps at indices greater than $(2^{d-1}-1)/C$. At the root, the second half of the first window has at least $(1-1/r_{P_0})r_{P_0}/2$ gaps at indices at least $2^{d-2}/C-1$. Set $N_d=\max\{3,\lfloor2^{d-2}/C-1\rfloor\}$ and $c'=c-\varepsilon$. For every internal node $P$, put $\lambda(P)=q_Pm_P$. If $\varepsilon>0$ and $\gamma$ is controlled only by the liminf, choose $0<\varepsilon'<\varepsilon$; otherwise set $\varepsilon'=0$. For all sufficiently large $d$, \eqref{eq:nodewise} gives
\[
 \lambda(P)\ge\frac{1-p}{2p}\left(1-\frac1{r_{P_0}}\right)(c-\varepsilon')\ln\ln N_d
\]
for every internal node $P$. Since $\ln\ln N_d=\ln d+O_C(1)$ and $(\ln d)/r_{P_0}\to0$,
\[
 (1-q_P)^{m_P}\le e^{-\lambda(P)}
 \le O_{C,\varepsilon}\!\left(d^{-c'(1-p)/(2p)}\right).
\]
Conditional on having reached depth $k$, the probability of taking the default leaf at that depth is bounded by the same quantity. Summing the disjoint first-default events over $k=0,\dots,d-1$ proves the claimed bound.
\end{proof}

The positive result of Theorem~\ref{thm:1} and the barrier of Theorem~\ref{thm:3} meet at the scale $\ln\ln n$ only in the following restricted sense: the construction succeeds for all $o(\ln\ln n)$ gaps under the separation hypothesis of Theorem~\ref{thm:1}, whereas the union-bound criterion fails for balanced-depth trees once the gaps have a nondecreasing minorant with positive liminf ratio to $\ln\ln n$ and the density budget is sufficiently small. Neither statement settles all oscillating sequences of gaps.

\section{Verification Receipts and Scope Boundary}\label{sec:receipts}

The proofs summarized above and the parameter tables are given in the six-page PDF of Zenodo version~3~\cite{Kaw2026-120}. The companion ZIP, \emph{Erdos 120 Certificates and Controls v2.zip}, contains six static files: \texttt{README.txt}, four JSON data files, and \texttt{SHA256SUMS.txt}. The JSON files record parameter certificates, exact-rational finite-tree simulation results, routing-tree barrier checks, and tamper controls. The ZIP contains no executable source code or scripts, so the recorded computations cannot be rerun from that archive alone. The recorded checks comprise $5{,}376$ exact-rational key checks ($3{,}456+1{,}920$), $15{,}000$ exact-rational Monte Carlo trials ($m\in\{2,3\}$, $d=2$, step-down ratios $1/2\to1/3\to1/4$ and $1/2\to1/4\to1/8$, with $0$ routing violations), $14$ parameter certificates for v3, Table~2, the barrier checks, and $5/5$ tamper rejections. The finite-tree simulations use small bounded-ratio trees.

The Erd\H{o}s Problem a Day review~\cite{EPAD120} of December~11, 2026 examined the Zenodo preprints, first version~2~\cite{Kaw2026-120-v2} and then version~3~\cite{Kaw2026-120}, rather than the present manuscript. It rated Theorem~1 and Corollary~2.2 of those preprints as verified; the rating came from an AI referee seat, and the record states that Theorem~3(B) was unchecked and that the work had not yet been refereed by a human.

\begin{table}[htbp]
\centering
\caption{Public receipts for Erd\H{o}s Problem~\#120.}\label{tab:receipts}
\begin{tabular}{@{}p{0.22\textwidth}p{0.72\textwidth}@{}}
\toprule
Artifact & Identifier / receipt \\
\midrule
Zenodo v3 & \href{https://doi.org/10.5281/zenodo.24993951}{\texttt{10.5281/zenodo.24993951}}: PDF preprint and static data ZIP \\
Zenodo v2 & \href{https://doi.org/10.5281/zenodo.24953748}{\texttt{10.5281/zenodo.24953748}} \\
EPAD review & December~11, 2026: verified for Theorem~1 and Corollary~2.2 of Zenodo v2/v3; Theorem~3(B) unchecked~\cite{EPAD120} \\
Static data ZIP & Recorded results: $5{,}376$ exact-rational key checks, $15{,}000$ trials ($0$ violations), $5/5$ tamper checks \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Scope boundary and provenance]
Theorem~\ref{thm:3} is a limitation of the union-bound proof method of Lemma~\ref{lem:union} for balanced-depth preorder routing trees; it provides no evidence against $\{1/n!\}$, $\{e^{-n^2}\}$, or the Erd\H{o}s similarity conjecture itself. The case of faster super-geometric decay is not settled here. The data archive records checks of finite trees; the asymptotic statements depend on the analytical arguments. AI systems assisted with drafting, formatting, and preparation of the archived data under the author's direction.
\end{remark}

\begingroup\raggedright

\endgroup

\end{document}